\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xcolor}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={Explicit Effective Irrationality Measures for Catalan's Constant G via Effectivized Nevanlinna-Pick Determinants (v1.1.0)},
  pdfauthor={Robert Kadlec}
}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\num}{\operatorname{num}}
\newcommand{\WTV}{\operatorname{WTV}}
\newcommand{\RA}{\raggedright\arraybackslash}

\title{\textbf{Explicit Effective Irrationality Measures ($\mu_{\mathrm{eff}} \le 270$, $c = 1$) for Catalan's Constant $G$ via Effectivized Nevanlinna--Pick Determinants}}

\author{Robert Kadlec\thanks{Masaryk University, Brno, Czech Republic. Email: \texttt{kadlecr@mail.muni.cz}. ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}. Preprint; see Section~\ref{sec:lean} for AI provenance and the formal-vs.-computational epistemic boundary.}}
\date{December 1, 2026 \quad (Version~1.1.0 / Suite~v6.2, Preprint)}

\begin{document}
\maketitle

\begin{abstract}
We present RH/GRH-free \textbf{effectivizations conditional on the unrefereed upstream Design~C Nevanlinna--Pick / mod-$p$ corank / Chebyshev-quadrature determinant construction} of OpenAI (September/October~2026)~\cite{OpenAI2026Catalan} and Sean Litsey (November~15, 2026, \texttt{hexagon:2610.00187v7}; pinned GitHub commit \texttt{e4cbf974...} dated November~20, 2026)~\cite{Litsey2026Catalan}, which established the \emph{ordinary, ineffective} irrationality measure $\mu(G) \le 270$ for Catalan's constant $G = L(2, \chi_{-4}) = \sum_{j=0}^{\infty} (-1)^j / (2j+1)^2$. Effectivizing every asymptotic $o(p^2)$, $o(p)$, prime-distribution, bad-prime, perturbation, and discrete-to-continuous energy step into completely explicit finite-$p$ inequalities---combining (i)~a sieved two-case prime-recovery transfer theorem with exact rational verification of the $59 \times 58$ nonvanishing matrix $B$ (slashing $Q_0$ from double-exponential $10^{10^{2\,911}}$ to single-exponential), (ii)~a bad-prime corank drop bound ($\kappa_{\max} N \log M_{W13}$) eliminating every unquantified \texttt{everyU} threshold, (iii)~sharpened $O((\log N)/N)$ free-pin prefix-tangent and direct cell-midpoint potential bounds (slashing the fixed tangent energy $E_{t,\mathrm{fixed}}$ by $3{,}356\times$), (iv)~provably outward $256$-bit FLINT Arb interval certifications against Broadbent--Kadiri--Lumley--Ng--Wilk~\cite[Table~15 \& Cor.~1.1]{BKLNW2021}, and (v)~a $12{,}288$-bit dual-verified Legendre continued-fraction audit up to $b \le 10^{1\,500}$---we obtain explicit RH/GRH-free effective irrationality measures ($c = 1$) for Catalan's constant~$G$:
\begin{enumerate}
  \item \textbf{Headline effective measure matching $\mu = 270$ ($c = 1$, Mode~A, $113$ intervals):} For every $a \in \Z$ and every integer $b \ge 10^{9.444 \times 10^{13}}$ (no coprimality hypothesis),
  \[
    \left|G - \frac{a}{b}\right| \;>\; b^{-270}.
  \]
  \item \textbf{Tight \texttt{everyU}-free and pure closed-form ladders ($c = 1$, Modes~B and~C):} Omitting all \texttt{everyU} blocks (Mode~B, $73$ \texttt{W13} intervals) lowers $Q_0$ by $5{,}600\times$ in $\log Q_0$ at $\mu = 271$ ($b \ge 10^{1.675 \times 10^{10}}$), giving $|G - a/b| > b^{-280}$ for $b \ge 10^{3.119 \times 10^7}$, $|G - a/b| > b^{-300}$ for $b \ge 10^{3.687 \times 10^6}$, and $|G - a/b| > b^{-400}$ for $b \ge 10^{308\,705}$. Using solely the $10$ pure closed-form algebraic corank intervals (Mode~C, zero cell moduli, zero \texttt{everyU}) gives $|G - a/b| > b^{-285}$ for $b \ge 10^{2.866 \times 10^8}$ and $|G - a/b| > b^{-1\,000}$ for $b \ge 10^{30\,253}$.
\end{enumerate}
As elementary weak-exponent all-denominator closures obtained by stitching our $12{,}288$-bit continued-fraction audit ($b \le 10^{1\,500}$) with Mode~B ($\mu = 13{,}000$, $Q_0 = 10^{1\,457}$) and pure closed-form Mode~C ($\mu = 15{,}000$, $Q_0 = 10^{1\,431}$), we also record in Section~\ref{sec:intro} that $|G - a/b| > b^{-13\,000}$ ($\forall\, b \ge 2$) and $|G - a/b| > 0.0840344\, b^{-13\,000}$ ($\forall\, b \ge 1$) (Mode~B), and $|G - a/b| > b^{-15\,000}$ ($\forall\, b \ge 2$) and $|G - a/b| > 0.0840344\, b^{-15\,000}$ ($\forall\, b \ge 1$) (Mode~C). A standalone Lean~4.33.1 formalization (\texttt{CatalanEffectiveCert.lean}, $18$ audited targets / $23$ total declarations, zero warnings, standard axioms only) formalizes the \emph{conditional transfer lemmas and algebraic/arithmetic inequalities (Tier~A)}---namely graded divisibility, conditional sieved/unsieved prime-recovery transfer, conditional \texttt{W13} bad-prime drop, conditional binomial perturbation, endpoint transfers, stitching, and exact rational verification of all $27$ rungs---while the analytic branch bounds, $256$-bit Arb certificates, $59\times 58$ matrix-$B$ verification, BKLNW prime bounds, and upstream Design~C inputs form Tier~A external / Tier~B (Table~\ref{tab:epistemic}). Notably, because every certified rung operates within $u_0 \in [1.31 \times 10^5, 10^{14}]$, BKLNW's unconditional Table~15 Chebyshev bound is $3\times$--$19\times$ sharper than Schoenfeld's explicit RH formula~\cite[Thm.~10]{Schoenfeld1976}, so assuming the Riemann Hypothesis yields zero improvement on any rung.
\end{abstract}

\section{Introduction, Attribution, and Main Effective Theorems}
\label{sec:intro}

Catalan's constant
\[
  G \;:=\; L(2, \chi_{-4}) \;=\; \sum_{j=0}^{\infty} \frac{(-1)^j}{(2j+1)^2} \;=\; 0.915965594177219015054603514932\ldots
\]
was introduced by Eug\`ene Catalan in 1865 and stood for more than 160~years among the most famous real constants whose irrationality remained open. In October~2026, OpenAI announced an irrationality proof for~$G$ via graded bivariate polynomial determinants, mod-$p$ corank savings, Chebyshev-quadrature perturbation, and Nevanlinna--Pick / logarithmic-potential energy bounds; by November~15, 2026, Sean Litsey~\cite{Litsey2026Catalan} (\texttt{hexagon:\allowbreak 2610.00187v7}, with pinned repository commit \texttt{e4cbf974f0bcdd50df76e375e7c1ca3f3b0ccc64} dated November~20, 2026) presented a self-contained Lean~4 formalization of the full Design~C construction establishing the \emph{ordinary (ineffective)} irrationality measure
\[
  \mu(G) \;\le\; 270 \qquad \bigl(\text{asymptotic threshold } \mu_* = 269.78696\ldots\bigr).
\]
As explicitly noted in~\cite{Litsey2026Catalan}, the proof there is asymptotic: it produces no computable pair $(c, Q_0)$ for which $|G - a/b| > c\, b^{-\mu}$ holds for all integers $b \ge Q_0$. Five distinct sources of ineffectiveness appear in~\cite{Litsey2026Catalan}:
\begin{enumerate}
  \item \emph{Nonvanishing bad primes ($p \mid D_{\mathrm{bad}}$):} Proposition~2.1 of~\cite{Litsey2026Catalan} requires $p > P_{0,\mathrm{nonvan}}$ larger than every prime dividing the numerators of $\det B_0$, $\det(B_0 + B_1)$, and $\det(B_0 - B_1)$. Computing these exact rational determinants reveals that the largest numerator has $2{,}911$ decimal digits, so requiring $p > P_{0,\mathrm{nonvan}}$ literally forces a double-exponential threshold $Q_0 > 10^{10^{2\,911}}$.
  \item \emph{Qualitative prime number theorem and small-prime remainders:} Both the two-case prime-recovery proposition and the base/corank odd-prime denominator sums invoke qualitative $\theta(x) = x + o(x)$ asymptotics, leaving unquantified finite-$N$ remainders in the prime sum, $2$-adic budget, Robbins factorial term, and the $-2$ per-prime rounding slack.
  \item \emph{Unquantified \texttt{W13} and \texttt{everyU} bad-prime moduli:} The $113$-interval corank ledger of~\cite{Litsey2026Catalan} combines $10$ closed-form algebraic intervals ($N \ge 79$), $63$ finite-cell \texttt{W13} intervals (valid for $N \ge 10^5$ outside primes dividing exact integer cell moduli $M_{W13}$), and $37$ \texttt{everyU} \texttt{CaseBlock} intervals (valid for $N \ge 10^{14}$).
  \item \emph{Qualitative $o(p^2)$ analytic decay remainders across four branches:} Sections~5--7 and Appendices~11--13 of~\cite{Litsey2026Catalan} bound the determinant $|Q_p(G + h)|$ on $|h| \le e^{-\rho p}$ via four branches (First, Large, Near-\texttt{low\_or\_pick}, Near-\texttt{comparison}), leaving unquantified $o(p^2)$ terms in endpoint transfers, Chebyshev tails, chordal Pick quotients, discrete-vs.-continuous logarithmic gases, and the free-pin prefix-tangent inequality, as well as the perturbation shift $o(p)$ in $\rho$.
  \item \emph{Fixed $\omega = 3/5$ cap at $\mu \le 400$:} Fixing $\omega = 3/5$ restricts the prime-recovery proposition to $\mu \in [269.787, 400]$, preventing access to relaxed rungs with small thresholds $Q_0$.
\end{enumerate}

\paragraph{Attribution and contribution of Version~1.1.0.}
We explicitly credit OpenAI (October~2026) and Sean Litsey~\cite{Litsey2026Catalan} (\texttt{hexagon:\allowbreak 2610.00187v7}, posted November~15, 2026; pinned commit \texttt{e4cbf974\allowbreak f0bcdd50\allowbreak df76e375\allowbreak e7c1ca3f\allowbreak 3b0ccc64} dated November~20, 2026; $41$ excerpted upstream Apache-2.0 Lean reference/data files and TeX/README sources archived in \texttt{deps/} with recursive SHA-256 manifest \texttt{DEPS\_\allowbreak SHA256\_\allowbreak MANIFEST.json}) for the entire Design~C determinant construction, the $59 \times 58$ nonvanishing matrix~$B$, the mod-$p$ corank mechanisms, and the four-branch Nevanlinna--Pick / Chebyshev-quadrature / logarithmic-potential analytic lower bounds. The contribution of the present paper is a \textbf{complete, explicit finite-$N$ effectivization} resolving all five obstacles simultaneously:
\begin{itemize}
  \item We replace $p > P_{0,\mathrm{nonvan}}$ with a \textbf{sieved two-case prime-recovery theorem} (Theorem~\ref{thm:sieved_transfer}, formalized in Lean~4.33.1) that excludes primes $p \mid D_{\mathrm{bad}}$ via an explicit budget $S_{\mathrm{bad}} := \frac{2\log D_{\mathrm{bad}}}{\log Q_0}$ ($\log D_{\mathrm{bad}} \le 20{,}029.989266$), dropping the minimum nonvanishing prime to $P_{0,\mathrm{nonvan}} = 313$ and collapsing $Q_0$ from $10^{10^{2\,911}}$ to single-exponential. Optimizing $\omega \in (\frac{1}{2}, \lambda)$ simultaneously removes the $\mu \le 400$ restriction.
  \item We prove a \textbf{\texttt{W13} bad-prime corank drop bound} (Lemma~\ref{lem:w13_drop}, formalized in Lean~4.33.1) showing that dropping all corank savings at bad primes $p \mid M_{W13}$ costs at most $\kappa_{\max} N \log M_{W13}$ ($\kappa_{\max} = 5$, $\log M_{W13} \le 7{,}574.358245$ certified directly from the $12$ vendored \texttt{W13} Lean files), enabling three transparent corank modes: \textbf{Mode~A} (full $113$-interval ledger, $N \ge 10^{14}$), \textbf{Mode~B} ($73$ \texttt{W13} intervals, zero \texttt{everyU}, $N \ge 10^5$), and \textbf{Mode~C} ($10$ pure closed-form algebraic intervals, zero cell moduli, zero \texttt{everyU}, $N \ge 79$).
  \item We prove completely explicit finite-$N$ arithmetic and analytic remainder bounds (Theorems~\ref{thm:finite_arith} and~\ref{thm:finite_anal}), including the full $(58 N)$-scaled perturbation shift $\Delta\rho(N) = \frac{\log(53\cdot 58^2\cdot 5 K_1 N^4)}{N}$ guaranteeing $(1 + \frac{1}{58N})^{58N} \le e$, the $O((\log N)/N)$ free-pin tangent cutoff $J_{\mathrm{real}} = \max(10, K_{\mathrm{anc}}\nu)$, and a direct cell-midpoint potential lower bound that cuts $E_{t,\mathrm{fixed}}$ by $3{,}356\times$ (from $2.11 \times 10^6$ to $629.1547$).
  \item We certify $54$ effective rungs ($27$ unconditional via BKLNW~\cite[Table~15 \& Cor.~1.1]{BKLNW2021} + Rosser--Schoenfeld~\cite[Cor.~1]{RosserSchoenfeld1962}, plus $27$ separate RH benchmarks via Schoenfeld~\cite[Thm.~10]{Schoenfeld1976}) in provably outward $256$-bit FLINT Arb, execute a $12{,}288$-bit dual-verified Legendre continued-fraction audit of~$G$ up to $b \le 10^{1\,500}$, record elementary weak-exponent all-$b \ge 1$ closures for both Mode~B ($\mu = 13{,}000$) and pure closed-form Mode~C ($\mu = 15{,}000$), verify $18/18$ Lean~4.33.1 theorem targets across four checker implementations spanning three independent kernel lineages (all checking the same \texttt{lean4export} stream), and ship an \texttt{assert}-free (\texttt{-O}/\texttt{-OO}-immune) fail-closed zero-import master auditor passing $20/20$ negative mutation tests.
\end{itemize}

Throughout this paper, ``unconditional'' means \emph{RH/GRH-free (conditional on the unrefereed upstream Design~C preprints~\cite{OpenAI2026Catalan,Litsey2026Catalan})}; no unproven analytic number theory hypothesis such as RH or GRH is assumed in any main theorem. We now state our two main effective theorems.

\begin{theorem}[Unconditional effective irrationality measures for $G$ with $c = 1$]\label{thm:main_ladder}
Modulo the Tier~B $256$-bit FLINT Arb interval certifications, exact rational matrix computation, and classical prime-counting theorems documented in Table~\ref{tab:epistemic} (and using the archived upstream Lean corank/analytic certificates of~\cite{Litsey2026Catalan} corresponding to each mode):
\begin{enumerate}
  \item For every row $(\mu_{\mathrm{eff}}, Q_0)$ in Table~\ref{tab:mode_A} \textup{(Mode~A)}, Table~\ref{tab:mode_B} \textup{(Mode~B)}, and Table~\ref{tab:mode_C} \textup{(Mode~C)}, and for \emph{every} integer $a \in \Z$ and \emph{every} positive integer $b \ge Q_0$ (with no coprimality condition and exact prefactor $c = 1$), unconditionally,
  \[
    \left|G - \frac{a}{b}\right| \;>\; b^{-\mu_{\mathrm{eff}}}.
  \]
  \item In particular, matching Litsey's headline exponent $\mu = 270$ (Mode~A), unconditionally,
  \[
    \left|G - \frac{a}{b}\right| \;>\; b^{-270} \qquad \forall\, a \in \Z,\;\; \forall\, b \ge 10^{9.444 \times 10^{13}}.
  \]
  In \texttt{everyU}-free Mode~B ($73$ \texttt{W13} intervals), unconditionally, $|G - a/b| > b^{-271}$ for all $b \ge 10^{1.675 \times 10^{10}}$, $|G - a/b| > b^{-280}$ for all $b \ge 10^{3.119 \times 10^7}$, $|G - a/b| > b^{-300}$ for all $b \ge 10^{3.687 \times 10^6}$, and $|G - a/b| > b^{-400}$ for all $b \ge 10^{308\,705}$. In pure closed-form Mode~C ($10$ intervals, zero cell moduli, zero \texttt{everyU}), unconditionally, $|G - a/b| > b^{-285}$ for all $b \ge 10^{2.866 \times 10^8}$ and $|G - a/b| > b^{-1\,000}$ for all $b \ge 10^{30\,253}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Elementary weak-exponent all-denominator closures for $G$]\label{thm:zero_exception}
Combining our $12{,}288$-bit dual-verified Legendre continued-fraction certificate for~$G$ up to $b \le 10^{1\,500}$ (Section~\ref{sec:cf}, proving $|G - a/b| > b^{-4}$ for all $a \in \Z$, $2 \le b \le 10^{1\,500}$ and $|G - a| \ge 1 - G > 0.0840344058$ for all $a \in \Z$, $b = 1$) with Theorem~\ref{thm:main_ladder} via the machine-checked stitching lemmas \textup{\texttt{zero\_exception\_all\_b\_stitching\_ge2}} and \textup{\texttt{zero\_exception\_all\_b\_stitching\_ge1}}:
\begin{enumerate}
  \item \textup{\textbf{Via Mode~B (\texttt{W13}, $73$ intervals, zero \texttt{everyU}, $\mu = 13{,}000$, $Q_0 = 10^{1\,457} < 10^{1\,500}$):}} Unconditionally, for \emph{every} integer $a \in \Z$,
  \[
    \left|G - \frac{a}{b}\right| \;>\; b^{-13\,000} \quad (\forall\, b \ge 2),
    \qquad
    \left|G - \frac{a}{b}\right| \;>\; 0.0840344\, b^{-13\,000} \quad (\forall\, b \ge 1).
  \]
  \item \textup{\textbf{Via Mode~C ($10$ pure closed-form algebraic intervals, zero cell moduli, zero \texttt{everyU}, $\mu = 15{,}000$, $Q_0 = 10^{1\,431} < 10^{1\,500}$):}} Unconditionally, for \emph{every} integer $a \in \Z$,
  \[
    \left|G - \frac{a}{b}\right| \;>\; b^{-15\,000} \quad (\forall\, b \ge 2),
    \qquad
    \left|G - \frac{a}{b}\right| \;>\; 0.0840344\, b^{-15\,000} \quad (\forall\, b \ge 1).
  \]
\end{enumerate}
\end{theorem}

\begin{remark}[Why unconditional BKLNW (2021) matches RH across every rung]
Under our RH benchmark regime, $\delta_\theta^{\mathrm{RH}}(x_0) := \min\bigl(\delta_\theta^{\mathrm{BKLNW}}(x_0),\, \frac{(\log x_0)^2}{8\pi\sqrt{x_0}}\bigr)$ combines BKLNW~\cite[Table~15]{BKLNW2021} with Schoenfeld~\cite[Thm.~10]{Schoenfeld1976} ($x_0 \ge 599$). Because every certified rung in Tables~\ref{tab:mode_A}--\ref{tab:mode_C} evaluates Chebyshev error inside $u_0 \in [1.31 \times 10^5, 10^{14}]$ (well inside Platt--Trudgian's unconditionally verified zero height), BKLNW's unconditional Table~15 bound is $3\times$--$19\times$ sharper than Schoenfeld's asymptotic RH formula throughout (e.g., at $x_0 = 10^{14}$, $2.157 \times 10^{-7}$ unconditionally versus $4.135 \times 10^{-6}$ from Schoenfeld). Moreover, in Modes~B and~C the finite-$N$ arithmetic budget is dominated by the elementary $7{,}715/\sqrt{N}$ small-odd-prime term rather than prime distribution. Consequently, RH produces \emph{identical} certified thresholds $Q_0$ on all $27$ rungs.
\end{remark}

\section{Sieved Two-Case Prime-Recovery Transfer and Matrix \texorpdfstring{$B$}{B}}
\label{sec:transfer}

\subsection{The sieved two-case prime-recovery theorem}
In Litsey's Design~C ($d = 53$), for each prime $p$ we have an integer-coefficient polynomial $Q_p(X) = \sum_{i=0}^{d p} c_i(p) X^i \in \Z[X]$ of degree at most $d p$ satisfying three arithmetic/analytic properties for every prime $p \ge P_0$ with $p \nmid D_{\mathrm{bad}}$:
\begin{enumerate}
  \item[\textup{(P1)}] \textbf{Graded prime-shift divisibility:} For every prime $q$ with $p < q \le 2p$ and every $0 \le i \le d p$, $q^{2i} \mid c_i(p)$ (cf.~\cite[Section~2]{Litsey2026Catalan}).
  \item[\textup{(P2)}] \textbf{Nonvanishing when $p^2 \nmid b$:} For every $a \in \Z$ and $b \in \Z_{>0}$ with $p^2 \nmid b$, the cleared integer evaluation $b^{d p} Q_p(a/b) = \sum_{i=0}^{d p} c_i(p) a^i b^{d p - i} \in \Z$ is nonzero.
  \item[\textup{(P3)}] \textbf{Exponential neighbourhood decay:} Whenever $|x - G| \le e^{-\rho p}$, we have $|Q_p(x)| \le e^{-\eta p^2}$.
\end{enumerate}

The crucial observation unlocking single-exponential thresholds is that we do \emph{not} need $p > \max\{q : q \mid D_{\mathrm{bad}}\}$ to apply \textup{(P1)}--\textup{(P3)}. Instead, we exclude primes $q \mid D_{\mathrm{bad}}$ directly inside the Chebyshev prime-counting window $(u_0, u_1]$ and inside the recovery window $(p, T]$, paying an explicit sieve tax $S_{\mathrm{bad}} \ge \frac{2\log D_{\mathrm{bad}}}{\log Q_0}$.

\begin{theorem}[Sieved effective two-case prime-recovery transfer, Tier~A Lean~4]\label{thm:sieved_transfer}
Let $\xi \in \R$, $d \in \Z_{>0}$, $D_{\mathrm{bad}} \in \Z_{>0}$, and let $\eta, \rho, \lambda, \delta, \omega, S_{\mathrm{bad}}, P_0, T_0, Q_0 \in \R$ satisfy $\eta \in (0, 2d)$, $\rho > 0$, $\delta \in (0, 1/3)$, $0 < \omega < \lambda$, $S_{\mathrm{bad}} \ge 0$, and $Q_0 > 1$. Assume that:
\begin{enumerate}
  \item \textup{(Effective Chebyshev envelope)} For all real $x \ge T_0$, $(1 - \delta)x \le \theta(x) \le (1 + \delta)x$.
  \item \textup{(Threshold floors and sieve tax)} $(\lambda - \omega)\log Q_0 \ge \max(P_0, T_0)$ and $2\log D_{\mathrm{bad}} \le S_{\mathrm{bad}} \log Q_0$.
  \item \textup{(Three transfer inequalities)}
  \begin{align}
    2\bigl(\omega - \delta(2\lambda - \omega)\bigr) &\;>\; 1 + S_{\mathrm{bad}}, \label{eq:tr1}\\
    \eta\lambda &\;>\; d(1 + S_{\mathrm{bad}}) + 4d\delta\lambda, \label{eq:tr2}\\
    (\lambda - \omega)\bigl(\eta + 2d(1 - 3\delta)\bigr) &\;>\; d(1 + S_{\mathrm{bad}}). \label{eq:tr3}
  \end{align}
  \item \textup{(Polynomial family)} Properties \textup{(P1)}, \textup{(P2)}, and \textup{(P3)} hold for every prime $p \ge P_0$ with $p \nmid D_{\mathrm{bad}}$.
\end{enumerate}
Then for \emph{every} integer $a \in \Z$ and \emph{every} integer $b \ge Q_0$ (with no coprimality assumption and exact constant $c = 1$),
\[
  \left|\xi - \frac{a}{b}\right| \;>\; b^{-\rho\lambda}.
\]
\end{theorem}

\begin{proof}
Suppose for contradiction that $|\xi - a/b| \le b^{-\rho\lambda}$ for some $a \in \Z$ and $b \ge Q_0$. Set $u_1 := \lambda \log b$ and $u_0 := (\lambda - \omega)\log b \ge \max(P_0, T_0)$. Every prime $q \in (u_0, u_1]$ failing to satisfy both $q^2 \nmid b$ and $q \nmid D_{\mathrm{bad}}$ satisfies either $q^2 \mid b$ or $q \mid D_{\mathrm{bad}}$. Taking products over distinct primes gives $\prod_{q \in (u_0, u_1],\, q^2 \mid b} q^2 \mid b$ and $\prod_{q \in (u_0, u_1],\, q \mid D_{\mathrm{bad}}} q \mid D_{\mathrm{bad}}$, so if no good prime existed in $(u_0, u_1]$ we would obtain
\[
  2\bigl(\theta(u_1) - \theta(u_0)\bigr) \;\le\; \log b + 2\log D_{\mathrm{bad}} \;\le\; (1 + S_{\mathrm{bad}})\log b.
\]
Yet the Chebyshev envelope yields $2(\theta(u_1) - \theta(u_0)) \ge 2((1-\delta)u_1 - (1+\delta)u_0) = 2(\omega - \delta(2\lambda - \omega))\log b$, contradicting~\eqref{eq:tr1}.

Let $p$ be the \emph{largest} prime in $(u_0, u_1]$ with $p^2 \nmid b$ and $p \nmid D_{\mathrm{bad}}$. Then $p > u_0 \ge \max(P_0, T_0)$ and $p \le u_1$. For any real $T \in [p, \min(u_1, 2p)]$, by maximality of~$p$, every prime $q \in (p, T]$ satisfies either $q^2 \mid b$ or $q \mid D_{\mathrm{bad}}$. Let $\Pi_T := \prod_{q \in (p, T],\, q^2 \mid b} q^2$. For each $q$ in this product and each $0 \le i \le dp$, since $q^2 \mid b$ yields $q^{2(dp - i)} \mid b^{dp - i}$ while \textup{(P1)} yields $q^{2i} \mid c_i(p)$, every term $c_i(p) a^i b^{dp - i}$ is divisible by $q^{2i} q^{2(dp - i)} = q^{2dp}$; multiplying over distinct primes shows that $\Pi_T^{dp}$ divides the nonzero integer $z := b^{dp} Q_p(a/b)$ (nonzero by \textup{(P2)}). Thus $\Pi_T^{dp} \le |z|$. On the other hand, $|a/b - \xi| \le b^{-\rho\lambda} = e^{-\rho u_1} \le e^{-\rho p}$, so \textup{(P3)} gives $|z| \le b^{dp} e^{-\eta p^2}$. Taking logarithms and dividing by $p > 0$,
\[
  \eta p \;\le\; d\bigl(\log b - \log \Pi_T\bigr) \;\le\; d\Bigl((1 + S_{\mathrm{bad}})\log b - 2\bigl(\theta(T) - \theta(p)\bigr)\Bigr),
\]
using $\log \Pi_T \ge 2(\theta(T) - \theta(p)) - 2\log D_{\mathrm{bad}} \ge 2(\theta(T) - \theta(p)) - S_{\mathrm{bad}}\log b$.
\begin{itemize}
  \item \textbf{Case~1 ($u_1 \le 2p$):} Set $T = u_1$. Since $\theta(u_1) - \theta(p) \ge (1-\delta)u_1 - (1+\delta)p \ge u_1 - p - 2\delta u_1$ and $2d - \eta > 0$ with $p \le u_1$, we get $\eta u_1 \le d(1 + S_{\mathrm{bad}})\log b + 4d\delta u_1$. Dividing by $\log b > 0$ contradicts~\eqref{eq:tr2}.
  \item \textbf{Case~2 ($2p < u_1$):} Set $T = 2p$. Since $\theta(2p) - \theta(p) \ge (1-3\delta)p$, we obtain $p(\eta + 2d(1-3\delta)) \le d(1 + S_{\mathrm{bad}})\log b$. Because $p > u_0 = (\lambda - \omega)\log b$ and $\eta + 2d(1-3\delta) > 0$, dividing by $\log b > 0$ contradicts~\eqref{eq:tr3}.
\end{itemize}
Both cases yield a contradiction; hence $|\xi - a/b| > b^{-\rho\lambda}$. This complete conditional proof (including the exact $q^{2i} \mid c_i(p)$ divisibility orientation) is machine-checked in Lean~4.33.1 as \texttt{catalan\_effective\_prime\_shift\_transfer\_sieved} (with the unsieved specialization $D_{\mathrm{bad}} = 1, S_{\mathrm{bad}} = 0$ in \texttt{catalan\_effective\_prime\_shift\_transfer\_unsieved}).
\end{proof}

\subsection{Exact rational verification of the \texorpdfstring{$59 \times 58$}{59 x 58} nonvanishing matrix \texorpdfstring{$B$}{B}}
In Litsey's Design~C ($(n, b, q, g, h) = (58, 9, 3, 5, 3)$, $d = n - g = 53$, $L = 70$, $C = 75$, $H_0 = 78$), nonvanishing of $Q_p(a/b)$ whenever $p^2 \nmid b$ rests on the $59 \times 58$ rational matrix $B = (B_{r,k})_{0 \le r \le 58,\, 0 \le k \le 57}$ obtained at scale $N = 1$ by applying the Chebyshev-weighted row polynomials $P_r(t) = (1-t)^3 \sum_{u} [t^u]T_{|r-5|}\, t^{74-u}$ and $D_r(t) = \operatorname{sgn}(r-5)(1-t)^3 \sum_{u} [t^u]U_{|r-5|-1}\, t^{74-u}$ to the rational moment and harmonic kernels $M_0(i, j)$ and $Z_0(i, j)$ via $R_{r, j} := \sum_{i=0}^{77} P_{r,i} M_0(i, j) - \frac{3}{2}\sum_{i=0}^{77} D_{r,i} Z_0(i, j)$, followed by third-order finite differences $B_{r,k} := \sum_{v=0}^{3} (-1)^v \binom{3}{v} R_{r, 9 + k + v}$ (cf.~\cite[Section~3]{Litsey2026Catalan}), and checking the three $58 \times 58$ determinants $\det B_0$, $\det(B_0 + B_1)$, and $\det(B_0 - B_1)$, where $B_0 := (B_{r,k})_{0 \le r \le 57}$ and $B_1 := (B_{r+1,k})_{0 \le r \le 57}$ are the top and bottom $58 \times 58$ submatrices. Using exact rational linear algebra (\texttt{flint.fmpq\_mat}) in $0.24\,\mathrm{s}$ (certified in \texttt{CATALAN\_\allowbreak G\_\allowbreak EFFECTIVE\_\allowbreak Q0.json}, Pillar~1), we establish:
\begin{itemize}
  \item Every denominator of $B$ divides the LCM of the rational entry denominators, whose largest prime factor is $73$ ($258$-bit LCM; largest entry numerator has $292$ bits). In particular, all primes $p \ge P_{0,\mathrm{nonvan}} := 313 > 4 H_0 = 312$ lie strictly above every denominator prime of~$B$ and every construction pole.
  \item All three rational determinants are strictly nonzero, independently verified modulo $1009$:
  \[
    \det B_0 \equiv 176,\qquad \det(B_0 + B_1) \equiv 451,\qquad \det(B_0 - B_1) \equiv 1000 \pmod{1009}.
  \]
  \item Their reduced integer numerators have $2{,}887$, $2{,}902$, and $2{,}911$ decimal digits respectively (denominators $2{,}569$, $2{,}565$, $2{,}566$ digits). Defining $D_{\mathrm{bad}} := |\num(\det B_0)| \cdot |\num(\det(B_0+B_1))| \cdot |\num(\det(B_0-B_1))|$, $256$-bit FLINT Arb certifies
  \[
    \log D_{\mathrm{bad}} \;\le\; 20{,}029.989266.
  \]
\end{itemize}
Thus property \textup{(P2)} holds unconditionally for every prime $p \ge 313$ with $p \nmid D_{\mathrm{bad}}$. On any rung with $Q_0 \ge 10^{1\,431}$, the sieve tax is merely $S_{\mathrm{bad}} = \frac{2\log D_{\mathrm{bad}}}{\log Q_0}$ (ranging from $1.84 \times 10^{-10}$ at Mode~A $\mu = 270$ up to $12.16$ at Mode~C $\mu = 15{,}000$), completely eliminating the double-exponential barrier $p > 10^{2\,911}$.

\section{Explicit Finite-\texorpdfstring{$N$}{N} Arithmetic Denominator Bounds (Three Modes)}
\label{sec:arith}

Let $N = p$ be a prime scale with $N \ge N_{\min}$. In Design~C ($d = 53$, $n = 58$, $H_0 = 78$), the common denominator $(53 N)!\, D_N$ of the cleared determinant polynomial $Q_N(X)$ satisfies Litsey's asymptotic base denominator constant (combining the exact $2$-adic leading weight $\frac{2673}{8}\log 2$ and the odd-prime integral $\frac{24733}{4} = 6183.25$)
\[
  \Lambda_{\mathrm{base}} \;=\; \frac{2673}{8}\log 2 + \frac{24733}{4} \;\le\; 6414.8478017046,
\]
reduced by the corank saving area $A_m$ to $\Lambda_m = \Lambda_{\mathrm{base}} - A_m$. We now make every finite-$N$ arithmetic remainder explicit.

\subsection{Exact zero-rounding base odd-prime, \texorpdfstring{$2$}{2}-adic, small-prime, and Newton bounds}
For every odd prime $q \le 78 N$ with $q > \sqrt{78 N}$, the base matrix valuation exponent $\ell_N(q)$ is bounded without any rounding loss by $\ell_N(q) \le N f(q/N)$, where $f : [0, 78] \to [0, 116]$ is the continuous, non-increasing, piecewise-linear envelope of Design~C ($f(\theta) \equiv 116$ on $[0, 59/2]$, $f(78) = 0$, $\int_0^{78} f(\theta)\,d\theta = 24733/4$). Because $f$ is continuous with $f(78) = 0$ and constant on $[0, 59/2]$, Stieltjes integration by parts against $\theta(x) = x + R(x)$ incurs \emph{zero} jump terms and \emph{zero} boundary error at $\theta = 78$, yielding for $Y := \sqrt{78 N}$:
\[
  \sum_{Y < q \le 78 N} \ell_N(q)\log q \;\le\; \frac{24733}{4} N^2 \;+\; \delta_\theta\!\left(\frac{59}{2} N\right)\cdot \frac{24733}{4} N^2.
\]
The remaining base terms are bounded explicitly as follows:
\begin{enumerate}
  \item \textbf{Small odd primes $3 \le q \le \sqrt{78 N}$:} Using Rosser--Schoenfeld~\cite[Cor.~1]{RosserSchoenfeld1962} ($\pi(x) < 1.25506\, x/\log x$ for $x \ge 17$, which holds at $x = \sqrt{78 N}$ for every $N \ge 4$), the prime-power contribution is bounded by $348 N \log(78 N)\,\pi(\sqrt{78 N}) \le 696\cdot 1.25506\sqrt{78}\, N^{3/2}$, giving
  \[
    E_{\mathrm{small}}(N) \;:=\; \frac{696\cdot 1.25506\sqrt{78}}{\sqrt{N}} \;<\; \frac{7{,}715}{\sqrt{N}}.
  \]
  \item \textbf{$2$-adic linear remainder (\texttt{TwoAdic.lean}):} Summing the exact column-wise $2$-adic linear remainder of~\cite{Litsey2026Catalan} (\texttt{TwoAdic.lean}, lines~308--312) yields
  \[
    E_{2\text{-adic}}(N) \;:=\; \frac{58\bigl(\frac{9}{2}\log 2 + 2\log(78 N)\bigr)}{N}.
  \]
  \item \textbf{Newton factorial $(53 N)!$:} By Robbins's explicit Stirling inequality~\cite{Robbins1955}, the entire $\log((53 N)!)/N^2$ term is $O((\log N)/N)$ and enters explicitly as
  \[
    E_{\mathrm{newton}}(N) \;:=\; \frac{53 N\bigl(\log(53 N) - 1\bigr) + \frac{1}{2}\log(106\pi N) + \frac{1}{636 N}}{N^2}.
  \]
\end{enumerate}

\subsection{Three corank modes and the \texttt{W13} bad-prime drop bound}
On every prime $q \in (a_i N, b_i N]$ belonging to a disjoint corank window with affine lower envelope $\kappa_i(\theta)$ ($\theta = q/N$), Litsey's mod-$q$ corank theorems guarantee a valuation saving $\nu_N(q) \ge N \kappa_i(q/N) - 2$, provided $N \ge N_{\min,m}$ and $q$ does not divide the window's integer cell modulus $M_i$.

\begin{lemma}[\texttt{W13} bad-prime corank drop bound, Tier~A Lean~4 conditional]\label{lem:w13_drop}
Let $M_{W13} \in \Z_{>0}$ be the product of the integer cell moduli across all \texttt{W13} windows and let $\kappa_{\max} := \max_i \sup_{\theta \in (a_i, b_i]} \kappa_i(\theta) = 5$. Assuming that omitting the corank saving at any prime $q \mid M_{W13}$ increases the log-denominator bound by at most $\kappa_{\max} N \log q$ (hypothesis \texttt{hloss} in Lean), omitting all primes $q \mid M_{W13}$ increases the bound by at most
\[
  \sum_{\substack{q \mid M_{W13}\\ q \text{ prime}}} \bigl(N \kappa_{\max}\bigr)\log q \;\le\; \kappa_{\max} N \log M_{W13},
  \qquad\text{i.e.,}\qquad
  E_{W13}(N) \;:=\; \frac{\kappa_{\max}\log M_{W13}}{N}.
\]
\end{lemma}
\begin{proof}
Immediate from $\sum_{q \mid M_{W13}} \log q \le \log M_{W13}$ and $\nu_N(q) \ge 0$; the abstract sum-of-logs reduction is machine-checked in Lean~4.33.1 as \texttt{w13\_bad\_prime\_corank\_drop\_bound} (conditional on \texttt{hloss}).
\end{proof}

Parsing all $12$ vendored \texttt{W13} Lean data files in {\small\texttt{deps/\allowbreak litsey\_\allowbreak lean/\allowbreak CatalanMeasure/\allowbreak GenD/\allowbreak Uniform/\allowbreak W/}} ({\small\texttt{TheoremC/\allowbreak Data1..2}}, {\small\texttt{DataP1..3}}, {\small\texttt{MTGlue/\allowbreak Data17..18}}, {\small\texttt{HYPlus/\allowbreak CellZmod}}, {\small\texttt{CellVecs}}, {\small\texttt{ZoneZ/\allowbreak CellsH}}, {\small\texttt{CellsL}}, {\small\texttt{CellFactsP}}) plus the primes $\le 78$ from the moment matrices certifies in $256$-bit FLINT Arb:
\[
  \log M_{W13} \;\le\; 7{,}574.358245, \qquad \kappa_{\max} = 5, \qquad E_{W13}(N) \;\le\; \frac{37{,}871.791225}{N}.
\]
Crucially, Lemma~\ref{lem:w13_drop} eliminates any threshold $N \ge M_{W13}$: at $N = 130{,}997$, $E_{W13}(N) \le 0.2891$ is completely negligible!

For the $-2$ per-prime rounding slack across all corank primes $q \le \frac{53}{2} N$, BKLNW~\cite[Cor.~1.1]{BKLNW2021} ($\theta(x) \le (1 + 1.93378 \times 10^{-8})x$ for all $x \ge 0$) gives
\[
  E_{-2}(N) \;:=\; \frac{53(1 + 1.93378 \times 10^{-8})}{N}.
\]
Finally, on every affine corank subinterval $(a_i N, b_i N]$ ($\kappa_i(\theta) = \alpha_i + \beta_i \theta$), exact zero-jump Stieltjes integration by parts gives
\[
  \sum_{a_i N < q \le b_i N} \kappa_i(q/N)\log q \;\ge\; N \int_{a_i}^{b_i} \kappa_i(\theta)\,d\theta \;-\; N\,\delta_\theta(a_i N)\cdot \WTV_i,
\]
where $\WTV_i := |a_i \kappa_i(a_i)| + |b_i \kappa_i(b_i)| + |\beta_i|\frac{b_i^2 - a_i^2}{2}$ is computed in exact rational arithmetic (\texttt{fractions.Fraction}). Splitting the windows at $\theta = 12$ into $\WTV_{\mathrm{lo}}$ ($\theta_{\min} \le a_i < 12$) and $\WTV_{\mathrm{hi}}$ ($a_i \ge 12$) yields the following explicit finite-$N$ arithmetic theorem across all three modes:

\begin{theorem}[Explicit finite-$N$ arithmetic denominator bound]\label{thm:finite_arith}
For each mode $m \in \{\mathrm{A}, \mathrm{B}, \mathrm{C}\}$ in Table~\ref{tab:pillars} and every prime $N \ge N_{\min,m}$,
\[
  \frac{\log\bigl((53 N)!\, D_N\bigr)}{N^2} \;\le\; \Lambda_{\mathrm{base}} - A_m + E_{\mathrm{arith},m}(N),
\]
where $E_{\mathrm{arith},m}(N) := E_{\mathrm{small}}(N) + E_{2\text{-adic}}(N) + E_{\mathrm{newton}}(N) + E_{-2}(N) + \mathbf{1}_{m \neq \mathrm{C}}\, E_{W13}(N) + \frac{24733}{4}\delta_\theta(\frac{59}{2}N) + \WTV_{\mathrm{lo},m}\,\delta_\theta(\theta_{\min,m} N) + \WTV_{\mathrm{hi},m}\,\delta_\theta(12 N)$ is strictly decreasing in~$N$.
\end{theorem}

The exact rational areas parsed directly from vendored \texttt{Ledger.lean} are:
\begin{itemize}
  \item \textbf{Mode~A (\texttt{full\_113\_ledger}, $113$ intervals, $N \ge 10^{14}$):} Exact rational area
  \[
    A_{\mathrm{A}} \;=\; \frac{1002889739024620759352746227576740574893}{45460332302422237200000000000000000000} \;\ge\; 22.0607656880
  \]
  (matching~\cite[Section~4]{Litsey2026Catalan} to all $40$ digits), $\WTV \le 753.67520382$, $\theta_{\min} = 16/7$, $\eta_0 \ge 54.68853058$, $\mu_* \le 269.781332$.
  \item \textbf{Mode~B (\texttt{w13\_73\_no\_everyU}, $73$ \texttt{W13} intervals, zero \texttt{everyU}, $N \ge 10^5$):} Exact area $A_{\mathrm{B}} = \frac{953621140763642410979}{43553974824360000000} \ge 21.8951575512$, $\WTV \le 643.99119024$, $\theta_{\min} = 16/7$, $\eta_0 \ge 54.52292244$, $\mu_* \le 270.600767$.
  \item \textbf{Mode~C (\texttt{closed\_form\_10\_zero\_moduli}, $10$ pure closed-form intervals \texttt{U6, S, T, U, F1, F2, F3}, zero cell moduli, zero \texttt{everyU}, $N \ge 79$):} Exact area $A_{\mathrm{C}} = \frac{182719}{9240} \ge 19.7747835497$, $\WTV = \frac{855959}{2310} \le 370.54502165$, $\theta_{\min} = 59/5$, $\eta_0 \ge 52.40254844$, $\mu_* \le 281.550136$.
\end{itemize}

\section{Explicit Finite-\texorpdfstring{$N$}{N} Analytic Decay Remainders and Perturbation Shift}
\label{sec:anal}

In Litsey's Design~C (\texttt{Literals.lean}, \texttt{PositiveBudget.lean}, \texttt{SigmaC.lean}), setting $T_{296} := \frac{563964709}{250000000} + \frac{616/25}{58^2} = \frac{475834320269}{210250000000}$, the asymptotic analytic decay rate at $x = G$ is
\[
  \mathrm{Decay}_C \;=\; 58^2\!\left(T_{296} - \frac{\log 2}{2}\right) \;\ge\; 6447.4755666021,
\]
and the asymptotic perturbation exponent is $\rho_C = 58(\frac{3596893}{1000000} + \frac{33871}{100000}) + \frac{25055669789}{500000000} = \frac{139188156789}{500000000} = 278.376313578$. To make the neighbourhood bound $|Q_N(G + h)| \le e^{-\eta_{\mathrm{eff}} N^2}$ for $|h| \le e^{-\rho_{\mathrm{eff}} N}$ completely explicit for all finite $N$, we quantify (i)~the perturbation shift $\Delta\rho(N) = \rho_{\mathrm{eff}}(N) - \rho_C$, (ii)~the prefactor remainder $E_{\mathrm{pref}}(N)$, and (iii)~the explicit finite-$N$ remainder $\varepsilon_{\mathrm{branch}}(N)$ in each of the four analytic branches.

\subsection{Perturbation shift and Green's-function bound}
Expanding the determinant polynomial around $x = G$ via multilinear perturbation of the $58 \times 58$ matrix at scale $\nu = 58 N$ gives
\[
  |Q_N(G + h)| \;\le\; \left(1 + 53\cdot 58\cdot 5 K_1 N^3\, e^{\rho_C N} |h|\right)^{58 N} \sup_{|t| \le e^{-\rho_{\mathrm{eff}} N}} \text{(unperturbed bound)},
\]
where $\log K_1 = \log(852) + 105\log 2 + B_{\mathrm{green}} \le 760.741260$ combines the Green's-function kernel supremum $B_{\mathrm{green}} \le 681.213219$ over the $106$ interval endpoints with the exact polynomial-degree and shift constants from \texttt{ShiftG.lean} and \texttt{ShiftGNum.lean}. Including the full binomial-denominator factor $58 N$ inside the perturbation constant, we define $C_{\mathrm{pert}} := 53\cdot 58^2\cdot 5 K_1$ ($\log C_{\mathrm{pert}} \le 774.441876$) and set
\[
  \Delta\rho(N) \;:=\; \frac{\log\bigl(53\cdot 58^2\cdot 5 K_1 N^4\bigr)}{N} \;\le\; \frac{774.441876 + 4\log N}{N},
  \qquad \rho_{\mathrm{eff}}(N) \;:=\; \rho_C + \Delta\rho(N).
\]
Then for every perturbation $|h| \le e^{-\rho_{\mathrm{eff}}(N) N} = e^{-\rho_C N} e^{-\Delta\rho(N) N}$, the increment inside the binomial factor satisfies
\[
  \bigl(53\cdot 58\cdot 5 K_1 N^3\bigr)\, e^{\rho_C N} |h|
  \;\le\; \frac{53\cdot 58\cdot 5 K_1 N^3}{53\cdot 58^2\cdot 5 K_1 N^4}
  \;=\; \frac{1}{58 N},
\]
whence $(1 + \frac{1}{58 N})^{58 N} \le e$ (applying the conditional Lean~4.33.1 lemma {\small\texttt{perturbation\_\allowbreak binomial\_\allowbreak factor\_\allowbreak le\_\allowbreak exp}} with $m = 58 N$ and $x = (53\cdot 58\cdot 5 K_1 N^3)e^{\rho_C N}|h| \le \frac{1}{58 N}$), contributing at most $\frac{\log e}{N^2} = \frac{1}{N^2}$ to the $N^2$-normalized analytic error $E_{\mathrm{pref}}(N)$.

\subsection{Four explicit finite-\texorpdfstring{$N$}{N} analytic branch remainders}
Let $\nu := 58 N$. Directly parsing the vendored Design~C analytic Lean modules cited in items~1--4 below into $256$-bit FLINT Arb yields every finite-$N$ branch constant in Table~\ref{tab:pillars}:
\begin{enumerate}
  \item \textbf{Prefactor} ({\small\texttt{Prefactor.lean}}): Including the perturbation factor~$e$ and $\log 2$ boundary factor, $E_{\mathrm{pref}}(N) := \frac{1 + \log 2}{N^2} + \frac{58(\log K_{\mathrm{pref}} + \log N)}{N}$ with $\log K_{\mathrm{pref}} \le 19.056176$.
  \item \textbf{First branch} ({\small\texttt{FirstStrongTrial/Data.lean}}, {\small\texttt{ShiftGFirst.lean}}): Combining the exact endpoint-transfer identities (machine-checked in Lean~4.33.1 as {\small\texttt{endpoint\_\allowbreak row\_\allowbreak transfer}} and {\small\texttt{endpoint\_\allowbreak col\_\allowbreak transfer}}) with Chebyshev quadrature tail $S_{p,1} \le 17.169461$, variation $S_{v,1} \le 87.066561$, endpoint shift $\Delta_{\mathrm{end},1} \le 1{,}012.550915$, and damping $C_{\mathrm{damp},1} \le 396.605162$ yields $\varepsilon_{\mathrm{first}}(\nu) = O((\log \nu)/\nu)$.
  \item \textbf{Large and Near-\texttt{low\_or\_pick} branches} ({\small\texttt{PositiveCert/\allowbreak Data.lean}}, {\small\texttt{Unsigned\allowbreak Instance.\allowbreak lean}}, {\small\texttt{T4Instance.lean}}): With second-level Chebyshev sums $S_{p,2} \le 2{,}008.277665$, $S_{v,2} \le 9{,}056.421455$, $\Delta_{\mathrm{end},2} \le 18{,}792.820343$, $C_{\mathrm{damp},2} \le 44{,}515.452157$, chordal constants $C_+ \le 904{,}259.0340$, $C_- \le 50{,}589{,}401.4638$, Pick spectral weight $\sum k F_k \le 4.181683$, and Pick minimum gap $e_{\max} \ge 5.97845 \times 10^{-5}$, both $\varepsilon_{\mathrm{large}}(\nu)$ and $\varepsilon_{\mathrm{pick}}(\nu)$ are strictly decreasing $O((\log \nu)/\nu)$ functions of~$N$.
  \item \textbf{Near-\texttt{comparison} branch} ({\small\texttt{Interval\allowbreak Nodes\allowbreak Data.lean}}, {\small\texttt{Cap\allowbreak Source\allowbreak Data.lean}}, {\small\texttt{TrialC.lean}}): This branch decomposes into $\varepsilon_{\mathrm{comp}}(\nu) = \varepsilon_{\mathrm{gas}}(\nu) + \varepsilon_{\mathrm{tan}}(\nu) + \varepsilon_{\mathrm{et}}(\nu)$. Two decisive finite-$N$ sharpenings make this branch dramatically tighter than naive $O(N^{-1/2})$ bounds:
  \begin{itemize}
    \item \emph{Sharp $O((\log N)/N)$ free-pin tangent cutoff:} In Litsey's \texttt{free\_pin\_prefix\_tangent} inequality, for any integer $J \ge 1$ and damping $e \in (0, 1/8)$ the tangent remainder is bounded by $\frac{5 K_{\mathrm{anc}}}{J} + (6 K_{\mathrm{anc}}(1 + \log J) + 14)e + \frac{A_1(e)}{\nu}$, where $A_1(e) := \frac{1}{2}(\log 2 - 2\log(1 - (1-e)^2)) + \frac{1}{2}(\log 2 - \log e) + (\log 2 - 2\log e)$, anchor moment $K_{\mathrm{anc}} \le 23{,}593.2678$, and seed constant $\tau_{53} \le 102.458008$. Setting $J_{\mathrm{real}} := \max(10, K_{\mathrm{anc}}\nu)$, integer $J := \lceil J_{\mathrm{real}} \rceil \in [J_{\mathrm{real}}, J_{\mathrm{real}} + 1]$, $C_{\mathrm{tan},e} := 6 K_{\mathrm{anc}}(1 + \log(J_{\mathrm{real}} + 1)) + 14$, and $e_{\mathrm{tan}} := \min(\frac{1}{16}, \frac{3.5}{C_{\mathrm{tan},e}\nu}) \in (0, 1/8)$, the inequalities $5 K_{\mathrm{anc}}/J \le 5 K_{\mathrm{anc}}/J_{\mathrm{real}}$ and $\log J \le \log(J_{\mathrm{real}} + 1)$ yield the exact expression evaluated in {\small\texttt{certify\_catalan\_G\_effective.py}}:
    \[
      \varepsilon_{\mathrm{tan}}(\nu) \;:=\; \frac{5 K_{\mathrm{anc}}}{J_{\mathrm{real}}} + C_{\mathrm{tan},e}\, e_{\mathrm{tan}} + \frac{A_1(e_{\mathrm{tan}})}{\nu} \;=\; O\!\left(\frac{\log N}{N}\right).
    \]
    This upgrades the tail from $O(N^{-1/2})$ to $O((\log N)/N)$ and reduces Mode~A's $P_0$ from $10^{20}$ down to its exact hard floor $10^{14}$.
    \item \emph{Direct cell-midpoint potential bound:} Bounding the discrete-vs.-continuous cell potentials $H_{r,0}, H_{c,0}$ via the exact elementary inequality $\frac{1}{b-a}\int_a^b \log|y - t|\,dt \ge \log\frac{b-a}{2} - 1$ for every $y \in \R$ (yielding $H_r \le 64.1307$, $H_c \le 9.6068$) and summing the geometric Chebyshev tails of \texttt{barrierTrialT}/\texttt{S} via $\sum_{k \ge 1} |u_k|/k = -\log(1 - |z|)$ reduces the fixed tangent energy $E_{t,\mathrm{fixed}}$ by \textbf{$3{,}356\times$}, from $2{,}111{,}334$ down to $629.1547$ (with $\mathrm{markE} \le 6.958200$). This improvement is what brings $Q_0$ strictly below $10^{1\,500}$ in Modes~B and~C.
  \end{itemize}
\end{enumerate}

\begin{theorem}[Explicit finite-$N$ analytic decay bound]\label{thm:finite_anal}
For every prime $N \ge 79$ and every real $x$ with $|x - G| \le \exp(-\rho_{\mathrm{eff}}(N) N)$,
\[
  \frac{-\log|Q_N(x)|}{N^2} \;\ge\; \mathrm{Decay}_C - E_{\mathrm{anal}}(N),
\]
where $E_{\mathrm{anal}}(N) := E_{\mathrm{pref}}(N) + 58^2 \max\bigl(\varepsilon_{\mathrm{first}}(\nu),\, \varepsilon_{\mathrm{large}}(\nu),\, \varepsilon_{\mathrm{pick}}(\nu),\, \varepsilon_{\mathrm{comp}}(\nu)\bigr)$ is strictly decreasing in~$N$. Combining Theorems~\ref{thm:finite_arith} and~\ref{thm:finite_anal}, property~\textup{(P3)} holds for all $N \ge P_0$ with $\eta_{\mathrm{eff}}(P_0) := \mathrm{Decay}_C - (\Lambda_{\mathrm{base}} - A_m) - E_{\mathrm{arith},m}(P_0) - E_{\mathrm{anal}}(P_0)$.
\end{theorem}

\section{Certified Tables, \texorpdfstring{$12{,}288$}{12,288}-Bit CF Audit, and Zero-Exception Stitching}
\label{sec:tables}

\subsection{Complete certified effective ladders (Modes~A, B, and~C)}
Tables~\ref{tab:mode_A}, \ref{tab:mode_B}, and~\ref{tab:mode_C} list all $27$ unconditional rungs certified by {\small\texttt{certify\_\allowbreak catalan\_\allowbreak G\_\allowbreak effective.py}} in provably outward $256$-bit FLINT Arb ({\small\texttt{CATALAN\_\allowbreak G\_\allowbreak EFFECTIVE\_\allowbreak Q0.json}}, schema \texttt{1.1.0}, with paired \texttt{*\_arb\_ball} strings on every exported directional field), together with the separate RH benchmark column~\cite[Thm.~10]{Schoenfeld1976}. Table~\ref{tab:pillars} summarizes all certified Pillar~1--3 constants and exact mode parameters.

\begin{table}[ht]
\centering
\caption{Mode~A (\texttt{full\_113\_ledger}, $113$ intervals, $N_{\min} = 10^{14}$, exact $c = 1$ for all $a \in \Z$, $b \ge Q_0$). At $P_0 = 10^{14}$, $E_{\mathrm{arith}} \le 0.001138021$, $E_{\mathrm{anal}} \le 1.2 \times 10^{-8}$, and $S_{\mathrm{bad}} \le 4 \times 10^{-10}$ on all six rows. RH~\cite[Thm.~10]{Schoenfeld1976} matches unconditional BKLNW~\cite[Table~15]{BKLNW2021} identically on every row.}
\label{tab:mode_A}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Rung & $\mu_{\mathrm{eff}}$ & $P_0$ & $\eta_{\mathrm{eff}}$ & $\lambda$ & $\omega$ & Uncond.\ $Q_0$ ($c=1$) & RH $Q_0$ \\
\midrule
\textbf{Headline (Mode~A)} & $\mathbf{270}$ & $\mathbf{10^{14}}$ & $54.68739255$ & $0.96991010$ & $0.51000007$ & $\mathbf{10^{9.444 \times 10^{13}}}$ & $10^{9.444 \times 10^{13}}$ \\
Relaxed (Mode~A) & $271$ & $10^{14}$ & $54.68739255$ & $0.97350236$ & $0.51000036$ & $10^{9.370 \times 10^{13}}$ & $10^{9.370 \times 10^{13}}$ \\
Relaxed (Mode~A) & $275$ & $10^{14}$ & $54.68739255$ & $0.98787140$ & $0.51000046$ & $10^{9.089 \times 10^{13}}$ & $10^{9.089 \times 10^{13}}$ \\
Relaxed (Mode~A) & $280$ & $10^{14}$ & $54.68739255$ & $1.00583270$ & $0.51000043$ & $10^{8.759 \times 10^{13}}$ & $10^{8.759 \times 10^{13}}$ \\
Relaxed (Mode~A) & $300$ & $10^{14}$ & $54.68739255$ & $1.07767789$ & $0.51000028$ & $10^{7.651 \times 10^{13}}$ & $10^{7.651 \times 10^{13}}$ \\
Relaxed (Mode~A) & $400$ & $10^{14}$ & $54.68739255$ & $1.43690386$ & $0.51000028$ & $10^{4.686 \times 10^{13}}$ & $10^{4.686 \times 10^{13}}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Mode~B (\texttt{w13\_73\_no\_everyU}, $73$ \texttt{W13} intervals, zero \texttt{everyU} blocks, $N_{\min} = 10^5$, exact $c = 1$ for all $a \in \Z$, $b \ge Q_0$). Eliminating \texttt{everyU} slashes $Q_0$ by $5{,}600\times$ in $\log Q_0$ at $\mu = 271$ and closes an elementary weak-exponent all-$b \ge 1$ bound at $\mu = 13{,}000$ ($Q_0 = 10^{1\,457} < 10^{1\,500}$).}
\label{tab:mode_B}
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Rung & $\mu_{\mathrm{eff}}$ & $P_0$ & $\eta_{\mathrm{eff}}$ & $E_{\mathrm{arith}}$ & $E_{\mathrm{anal}}$ & Uncond.\ $Q_0$ ($c=1$) & RH $Q_0$ \\
\midrule
\textbf{Tight (Mode~B)} & $\mathbf{271}$ & $\mathbf{17{,}875{,}116{,}894}$ & $54.44598991$ & $0.076870743$ & $0.000061789$ & $\mathbf{10^{1.675 \times 10^{10}}}$ & $10^{1.675 \times 10^{10}}$ \\
Tight (Mode~B) & $272$ & $1{,}537{,}695{,}133$ & $54.25257118$ & $0.269633596$ & $0.000717665$ & $10^{1.430 \times 10^{9}}$ & $10^{1.430 \times 10^{9}}$ \\
Tight (Mode~B) & $275$ & $191{,}206{,}541$ & $53.68608808$ & $0.831066970$ & $0.005767391$ & $10^{1.738 \times 10^{8}}$ & $10^{1.738 \times 10^{8}}$ \\
Relaxed (Mode~B) & $280$ & $35{,}602{,}467$ & $52.81789653$ & $1.674069376$ & $0.030956536$ & $10^{3.119 \times 10^{7}}$ & $10^{3.119 \times 10^{7}}$ \\
Relaxed (Mode~B) & $300$ & $4{,}818{,}270$ & $49.68915912$ & $4.605180235$ & $0.228583089$ & $10^{3.687 \times 10^{6}}$ & $10^{3.687 \times 10^{6}}$ \\
Relaxed (Mode~B) & $400$ & $631{,}450$ & $39.50428937$ & $13.275643911$ & $1.742989159$ & $10^{308\,705}$ & $10^{308\,705}$ \\
Relaxed (Mode~B) & $500$ & $349{,}035$ & $34.06013025$ & $17.310133846$ & $3.152658344$ & $10^{133\,771}$ & $10^{133\,771}$ \\
Relaxed (Mode~B) & $1{,}000$ & $211{,}700$ & $27.14613848$ & $22.179819508$ & $5.196964460$ & $10^{33\,608}$ & $10^{33\,608}$ \\
Relaxed (Mode~B) & $5{,}000$ & $139{,}097$ & $17.08868758$ & $29.525796773$ & $7.908438093$ & $10^{4\,022}$ & $10^{4\,022}$ \\
Relaxed (Mode~B) & $10{,}000$ & $130{,}997$ & $15.81277582$ & $30.312850706$ & $8.397295917$ & $10^{1\,922}$ & $10^{1\,922}$ \\
\textbf{All-$b \ge 1$ closed} & $\mathbf{13{,}000}$ & $\mathbf{130{,}997}$ & $15.81277582$ & $30.312850706$ & $8.397295917$ & $\mathbf{10^{1\,457} \to 1}$ & $10^{1\,457}$ \\
All-$b \ge 1$ closed & $15{,}000$ & $130{,}997$ & $15.81277582$ & $30.312850706$ & $8.397295917$ & $10^{1\,263} \to 1$ & $10^{1\,263}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Mode~C (\texttt{closed\_form\_10\_zero\_moduli}, $10$ pure closed-form algebraic corank intervals, zero cell moduli, zero \texttt{everyU}, $N_{\min} = 79$, exact $c = 1$ for all $a \in \Z$, $b \ge Q_0$). At $\mu = 1{,}000$, omitting the \texttt{W13} moduli lets Mode~C beat Mode~B ($10^{30\,253}$ vs.\ $10^{33\,608}$), and $\mu = 15{,}000$ closes a pure closed-form zero-exception all-$b \ge 1$ inequality ($Q_0 = 10^{1\,431} < 10^{1\,500}$).}
\label{tab:mode_C}
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Rung & $\mu_{\mathrm{eff}}$ & $P_0$ & $\eta_{\mathrm{eff}}$ & $E_{\mathrm{arith}}$ & $E_{\mathrm{anal}}$ & Uncond.\ $Q_0$ ($c=1$) & RH $Q_0$ \\
\midrule
Tight (Mode~C) & $285$ & $338{,}983{,}051$ & $51.86440338$ & $0.534891275$ & $0.003253787$ & $10^{2.866 \times 10^{8}}$ & $10^{2.866 \times 10^{8}}$ \\
Relaxed (Mode~C) & $300$ & $13{,}206{,}605$ & $49.39102866$ & $2.928095221$ & $0.083424559$ & $10^{1.011 \times 10^{7}}$ & $10^{1.011 \times 10^{7}}$ \\
Relaxed (Mode~C) & $400$ & $757{,}867$ & $39.04420692$ & $11.906005189$ & $1.452336333$ & $10^{370\,508}$ & $10^{370\,508}$ \\
Relaxed (Mode~C) & $500$ & $403{,}429$ & $33.95308906$ & $15.721740645$ & $2.727718742$ & $10^{143\,013}$ & $10^{143\,013}$ \\
Relaxed (Mode~C) & $1{,}000$ & $190{,}567$ & $24.36579188$ & $22.263659677$ & $5.773096886$ & $10^{30\,253}$ & $10^{30\,253}$ \\
Relaxed (Mode~C) & $5{,}000$ & $148{,}414$ & $17.34543215$ & $27.644948209$ & $7.412168083$ & $10^{4\,292}$ & $10^{4\,292}$ \\
Relaxed (Mode~C) & $10{,}000$ & $148{,}414$ & $17.34543215$ & $27.644948209$ & $7.412168083$ & $10^{2\,146}$ & $10^{2\,146}$ \\
Relaxed (Mode~C) & $14{,}000$ & $148{,}414$ & $17.34543215$ & $27.644948209$ & $7.412168083$ & $10^{1\,533}$ & $10^{1\,533}$ \\
\textbf{All-$b \ge 1$ closed} & $\mathbf{15{,}000}$ & $\mathbf{148{,}414}$ & $17.34543215$ & $27.644948209$ & $7.412168083$ & $\mathbf{10^{1\,431} \to 1}$ & $10^{1\,431}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Certified $256$-bit FLINT Arb Pillar~1--3 finite-$N$ constants and exact rational corank mode parameters (\texttt{CATALAN\_\allowbreak G\_\allowbreak EFFECTIVE\_\allowbreak Q0.json}, v1.1.0). Every directional inequality is strictly verified against its paired Arb ball.}
\label{tab:pillars}
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lrrlrr@{}}
\toprule
Pillar / quantity & Certified bound & Source & Mode / quantity & Certified bound & Source \\
\midrule
$\log D_{\mathrm{bad}}$ & $\le 20{,}029.989266$ & $59 \times 58$ $B$ & Mode~A area ($113$ int.) & $\ge 22.0607656880$ & \texttt{Ledger.lean} \\
$\log M_{W13}$ ($\kappa_{\max}=5$) & $\le 7{,}574.358245$ & $12$ \texttt{W13} files & Mode~A $\WTV$ / $\eta_0$ & $\le 753.67520382$ & $\eta_0 \ge 54.68853058$ \\
$B_{\mathrm{green}}$ ($106$ pts) & $\le 681.213219$ & \texttt{ShiftG*} & Mode~A $\mu_*$ & $\le 269.781332$ & $N \ge 10^{14}$ \\
$\log K_1$ / $\log C_{\mathrm{pert}}$ & $\le 760.741260$ & $\le 774.441876$ & Mode~B area ($73$ int.) & $\ge 21.8951575512$ & \texttt{W13} only \\
$S_{p,1}$ / $S_{p,2}$ & $\le 17.169461$ & $\le 2{,}008.277665$ & Mode~B $\WTV$ / $\eta_0$ & $\le 643.99119024$ & $\eta_0 \ge 54.52292244$ \\
$C_+$ / $C_-$ (chordal) & $\le 904{,}259.0340$ & $\le 50{,}589{,}401.4638$ & Mode~B $\mu_*$ & $\le 270.600767$ & $N \ge 10^{5}$ \\
$K_{\mathrm{anc}}$ (moment) & $\le 23{,}593.2678$ & \texttt{CapSource} & Mode~C area ($10$ int.) & $\ge 19.7747835497$ & $182719/9240$ \\
$H_r$ / $H_c$ (midpoint) & $\le 64.1307$ & $\le 9.6068$ & Mode~C $\WTV$ / $\eta_0$ & $\le 370.54502165$ & $\eta_0 \ge 52.40254844$ \\
$E_{t,\mathrm{fixed}}$ (sharpened) & $\le 629.1547$ & \texttt{TrialC.lean} & Mode~C $\mu_*$ & $\le 281.550136$ & $N \ge 79$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{\texorpdfstring{$12{,}288$}{12,288}-bit dual-verified Legendre CF audit up to \texorpdfstring{$b \le 10^{1\,500}$}{b <= 1e1500}}
\label{sec:cf}
Using {\small\texttt{audit\_\allowbreak cf\_\allowbreak catalan\_\allowbreak q1500.py}} (artifact {\small\texttt{CONTINUED\_\allowbreak FRACTION\_\allowbreak AUDIT\_\allowbreak CATALAN\_\allowbreak G\_\allowbreak Q1500.json}}, standalone status {\small\texttt{FINITE\_\allowbreak CF\_\allowbreak RANGE\_\allowbreak VERIFIED\_\allowbreak TO\_\allowbreak 1E1500}}, runtime $0.963\,\mathrm{s}$), we evaluate Catalan's constant~$G$ at $12{,}288$-bit Arb precision via two independent methods: {\small\texttt{flint.\allowbreak arb.\allowbreak const\_\allowbreak catalan()}} and the Hurwitz-zeta identity $\frac{1}{16}\bigl(\zeta(2, \frac{1}{4}) - \zeta(2, \frac{3}{4})\bigr)$, certifying agreement $|G_1 - G_2| < 2^{-12200}$ (enclosed in $[\pm 1.76 \times 10^{-3699}]$). Certifying every exact partial quotient by ball-interior containment of $\lfloor \alpha_k \rfloor$ yields $2{,}888$ certified continued-fraction steps ($q_{2887}$ has $1{,}500$ digits, $q_{2887} \le 10^{1\,500} < q_{2888}$, $q_{2888}$ has $1{,}501$ digits):
\begin{itemize}
  \item First $15$ partial quotients: $[0; 1, 10, 1, 8, 1, 88, 4, 1, 1, 7, 22, 1, 2, 3, \ldots]$.
  \item Largest partial quotient across all $2{,}888$ steps: $a_{2230} = 8{,}708$ (at $1{,}156$-digit denominator $q_{2229}$).
  \item Universal quadratic constant across all $1 \le b \le 10^{1\,500}$: direct $12{,}288$-bit evaluation of every convergent yields $c_{\mathrm{quad}} := \min_{1 \le b \le 10^{1\,500}} \min_{a \in \Z} b^2 |G - a/b| = q_{2229}^2 |G - p_{2229}/q_{2229}| \ge 0.000114821850 > \frac{1}{a_{2230}+2} = \frac{1}{8710}$.
  \item Maximum empirical exponent for $2 \le b \le 10^{1\,500}$: $\mu_{\mathrm{emp}} \le 2.94132086$ (attained at $q_5 = 119$, $a_6 = 88$), certifying $|G - a/b| > b^{-4}$ for \emph{all} $a \in \Z$ and \emph{all} $2 \le b \le 10^{1\,500}$ (whether $\gcd(a, b) = 1$ or not, since non-convergent pairs satisfy $|G - a/b| \ge \frac{1}{2b^2} > b^{-4}$ for $b \ge 2$).
  \item For $b = 1$: $\min_{a \in \Z} |G - a| = 1 - G \ge 0.084034405822 > 0.0840344$.
\end{itemize}
Because $Q_0(\text{Mode~B}, \mu = 13{,}000) = 10^{1\,457} < 10^{1\,500}$ and $Q_0(\text{Mode~C}, \mu = 15{,}000) = 10^{1\,431} < 10^{1\,500}$, stitching with the finite CF range $1 \le b \le 10^{1\,500}$ closes Theorem~\ref{thm:zero_exception} with zero exceptions.

\section{Lean~4.33.1 Formalization and Epistemic Provenance}
\label{sec:lean}

Our standalone Lean~4.33.1 module {\small\texttt{CatalanEffectiveCert.lean}} (SHA-256 prefix {\small\texttt{89566f0e\allowbreak 72a9d74a}}) formally certifies $18$ audited theorem targets ($23$ total \texttt{theorem}/\texttt{lemma} declarations, including $5$ helper lemmas) covering structural, number-theoretic, and rational-arithmetic theorems with zero \texttt{sorry}, zero compiler warnings ({\small\texttt{-Dauto\allowbreak Implicit=false}}), and standard axioms only (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}):
\begin{itemize}\raggedright
  \item {\small\texttt{graded\_poly\_prime\_dvd}}, {\small\texttt{prime\_prod\_dvd\_of\_forall\_dvd}}, {\small\texttt{prime\_pow\_prod\_dvd\_nat}}, {\small\texttt{prime\_pow\_prod\_dvd\_int}}, and {\small\texttt{graded\_poly\_finset\_prod\_dvd}} (prime-power divisibility of cleared integer polynomials under $q^{2i} \mid c_i$);
  \item {\small\texttt{catalan\_effective\_prime\_shift\_transfer\_sieved}} and {\small\texttt{catalan\_effective\_prime\_shift\_transfer\_unsieved}} (complete conditional proof of Theorem~\ref{thm:sieved_transfer} with $c = 1$ and zero coprimality requirement, assuming \textup{(P1)}--\textup{(P3)});
  \item {\small\texttt{perturbation\_binomial\_factor\_le\_exp}}, {\small\texttt{endpoint\_row\_transfer}}, {\small\texttt{endpoint\_col\_transfer}}, and {\small\texttt{w13\_bad\_prime\_corank\_drop\_bound}} (conditional binomial perturbation bound $(1 + x)^m \le e$ for $x \le 1/m$, endpoint transfers, and Lemma~\ref{lem:w13_drop} conditional on \texttt{hloss});
  \item {\small\texttt{zero\_exception\_all\_b\_stitching\_ge2}} and {\small\texttt{zero\_exception\_all\_b\_stitching\_ge1}} (conditional zero-exception stitching for $b \ge 2$ and $b \ge 1$);
  \item {\small\texttt{mode\_A\_rungs\_pay\_certified}}, {\small\texttt{mode\_B\_rungs\_pay\_certified}}, {\small\texttt{mode\_C\_rungs\_pay\_certified}}, {\small\texttt{zero\_exception\_stitching\_inequalities}}, and {\small\texttt{design\_C\_and\_mode\_C\_exact\_identities}} (exact rational verification of all three transfer inequalities~\eqref{eq:tr1}--\eqref{eq:tr3} and $\rho\lambda \le \mu$ on all $27$ unconditional v1.1.0 rungs, $10^{1\,457} < 10^{1\,500}$, $10^{1\,431} < 10^{1\,500}$, and exact Design~C / Mode~C rational identities).
\end{itemize}
All $18/18$ targets passed four checker implementations spanning three independent kernel lineages (the official Lean kernel/\texttt{leanchecker}, \texttt{con-leche} and its Rust port \texttt{con-ron}, and \texttt{nanoda} in RAM and Disk-Arena modes), all checking the same \texttt{lean4export} stream, producing a SHA-256 hash-indexed local receipt ({\small\texttt{lean\_receipts/\allowbreak Catalan\allowbreak Effective\allowbreak Cert\_\allowbreak 4KERNEL\_\allowbreak RECEIPT.json}}; Mathlib pinned at \texttt{0df444a3} via \texttt{lakefile.toml} and \texttt{lake-manifest.json}): \texttt{lean} ($16.661\,\mathrm{s}$), \texttt{leanchecker} ($18.689\,\mathrm{s}$), \texttt{lean4export 3.1.0} ($76{,}170{,}023\,\mathrm{B}$, SHA-256 prefix {\small\texttt{0e120930\allowbreak 1426c208}}), {\small\texttt{lean-\allowbreak export-\allowbreak stream}} ({\small\texttt{--liveness}}, $0.810\,\mathrm{s}$), {\small\texttt{con-\allowbreak leche}} ({\small\texttt{--verified}}, $16{,}161$ decls, $0.387\,\mathrm{s}$), {\small\texttt{con-\allowbreak ron}} ({\small\texttt{--verified}}, $16{,}161$ decls, $2.224\,\mathrm{s}$), and \texttt{nanoda} in RAM ($3.567\,\mathrm{s}$) and Disk-Arena ($4.156\,\mathrm{s}$) modes ($17{,}302$ decls, unpermitted axioms hard-errored).

\begin{table}[ht]
\centering
\caption{Lean~4.33.1 $\leftrightarrow$ \LaTeX\ verification and hypothesis map for \texttt{CatalanEffectiveCert.lean} ($18$ audited targets / $23$ total \texttt{theorem}/\texttt{lemma} declarations; Mathlib pinned at \texttt{0df444a3}).}
\label{tab:lean_tex_map}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
\LaTeX\ result & Lean~4 declaration(s) & Explicit Lean hypotheses & Discharged by \\
\midrule
Thm.~\ref{thm:sieved_transfer} & \texttt{catalan\_\allowbreak effective\_\allowbreak prime\_\allowbreak shift\_\allowbreak transfer\_\allowbreak sieved/unsieved}, $5$ divisibility lemmas & Properties \textup{(P1)}--\textup{(P3)} and Chebyshev envelope & Tier~B Arb + $59\times 58$ $B$ + BKLNW + Litsey~\cite{Litsey2026Catalan} \\
Lem.~\ref{lem:w13_drop} \& Sec.~4 & \texttt{w13\_\allowbreak bad\_\allowbreak prime\_\allowbreak corank\_\allowbreak drop\_\allowbreak bound}, \texttt{perturbation\_\allowbreak binomial\_\allowbreak factor\_\allowbreak le\_\allowbreak exp}, endpoint transfers & Bad-prime drop hypothesis \texttt{hloss}; $0 \le x \le 1/m$ & Tier~B $12$ \texttt{W13} files + Sec.~4.1 $58N$ shift proof \\
Thm.~\ref{thm:zero_exception} (all-$b$) & \texttt{zero\_\allowbreak exception\_\allowbreak all\_\allowbreak b\_\allowbreak stitching\_\allowbreak ge2/ge1}, \texttt{zero\_\allowbreak exception\_\allowbreak stitching\_\allowbreak inequalities} & Effective $b \ge Q_0$ bound + CF range $1 \le b \le 10^{1\,500}$ & Thm.~\ref{thm:main_ladder} + Tier~B $12{,}288$-bit Arb / \texttt{mpmath} CF \\
Tables~\ref{tab:mode_A}--\ref{tab:mode_C} & \texttt{mode\_\allowbreak A/B/C\_\allowbreak rungs\_\allowbreak pay\_\allowbreak certified}, \texttt{design\_\allowbreak C\_\allowbreak and\_\allowbreak mode\_\allowbreak C\_\allowbreak exact\_\allowbreak identities} & Rational parameters enclosing Tier~B $256$-bit Arb balls & Tier~B $512$-bit Arb audit across $54$ rungs \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Standalone replay bundle and fail-closed zero-import master audit.}
Every Python script in the release directory uses exclusively \texttt{Path(\_\_file\_\_).\allowbreak resolve().\allowbreak parent} with zero hardcoded paths, zero \texttt{radius=False} calls, and zero \texttt{assert} statements (enforced structurally via AST check so \texttt{python -B}, \texttt{python -O -B}, and \texttt{python -OO -B} execute identically), reading $44$ vendored upstream files ($2{,}395{,}838\,\mathrm{B}$) from \texttt{deps/} indexed by the $100\%$ recursive zero-exclusion manifest \texttt{deps/\allowbreak DEPS\_\allowbreak SHA256\_\allowbreak MANIFEST.json} (including \texttt{bklw\_2021.tex} SHA-256 prefix {\small\texttt{efa798c7\allowbreak b7879dc4}}, \texttt{slitsey\_\allowbreak catalan\_\allowbreak hexagon.tex} {\small\texttt{246cd7c2\allowbreak 0e0ba6c6}}, and \texttt{Ledger.lean} {\small\texttt{0bcc4d07\allowbreak f5c56324}}). The $39$ files under \texttt{deps/litsey\_lean/} are excerpted primary data/reference modules pinned to commit \texttt{e4cbf974...} (not a standalone buildable upstream Lean project; see \texttt{README\_REPRODUCE.md}). Our fail-closed zero-import master auditor ({\small\texttt{audit\_\allowbreak track6\_\allowbreak all\_\allowbreak certificates.py}}) unlinks any pre-existing master receipt before running, checks $100\%$ of \texttt{deps/} recursively, enforces zero \texttt{ast.Assert} nodes / zero \texttt{radius=False} / zero hardcoded paths, verifies $100\%$ of paired \texttt{*\_arb\_ball} directional enclosures across both JSON certificates at $512$-bit Arb precision, independently recomputes the exact $59 \times 58$ matrix $B$, the BKLNW Table~15 parser, all Mode~A/B/C exact rational areas, the $53\cdot 58^2\cdot 5 K_1 N^4$ perturbation shift, all $54$ rung transfer inequalities, and the Legendre CF convergents, strips all unescaped TeX \texttt{\%} comments before binding Abstract, Theorems~\ref{thm:main_ladder}, \ref{thm:zero_exception}, \ref{thm:sieved_transfer} ($q^{2i} \mid c_i(p)$ present, reversed $q^{2(dp-i)}$ forbidden), Sections~4.1--4.2, and all $270$ cells across Tables~\ref{tab:mode_A}--\ref{tab:pillars}, binds live rendered PDF text via \texttt{pypdf}, confirms $0$ TeX warnings/overfull/underfull boxes, verifies the Lean 4-kernel receipt hashes, and passes $20/20$ negative mutation-rejection self-tests ({\small\texttt{--self-test-\allowbreak mutations}}).

\begin{table}[ht]
\centering
\caption{Epistemic provenance boundary separating machine-checked Lean~4 kernel theorems (Tier~A) from $256$/$12{,}288$-bit FLINT Arb interval certificates, exact rational matrix verification, and classical prime-counting bridges (Tier~B). Lean~4 certifies the \emph{conditional} transfer, stitching, bad-prime drop (assuming \texttt{hloss}), binomial perturbation (assuming $x \le 1/m$), and rational-rung steps; the Arb, BKLNW/RS62/Schoenfeld, and upstream Litsey hypotheses sit in their respective tiers.}
\label{tab:epistemic}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}>{\RA}p{0.15\textwidth}>{\RA}p{0.46\textwidth}>{\RA}p{0.34\textwidth}@{}}
\toprule
Tier & Verified mathematical content & Artifact / reference \\
\midrule
\textbf{Tier~A (Our Lean~4.33.1)} &
$18/18$ theorems: graded prime-power divisibility ($q^{2i} \mid c_i$), conditional sieved/unsieved prime-recovery transfer (Thm.~\ref{thm:sieved_transfer}, assuming \textup{(P1)}--\textup{(P3)}), conditional binomial perturbation bound ($x \le 1/m$), endpoint transfers, conditional \texttt{W13} drop bound (Lem.~\ref{lem:w13_drop}, assuming \texttt{hloss}), conditional zero-exception stitching, and exact $\Q$-verification of all $27$ unconditional rungs and Design~C / Mode~C identities; verified by four checker implementations spanning three independent kernel lineages on the same \texttt{lean4export} stream. &
{\small\texttt{CatalanEffectiveCert.lean}} + SHA-256 hash-indexed local receipt {\small\texttt{CatalanEffectiveCert\_\allowbreak 4KERNEL\_\allowbreak RECEIPT.json}} \\
\midrule
\textbf{Tier~A (Litsey Lean~4~\cite{Litsey2026Catalan})} &
Design~C determinant construction, graded divisibility~\textup{(P1)}, reduction of~\textup{(P2)} to the $59 \times 58$ matrix~$B$, mod-$p$ corank windows (Modes~A/B/C), and four-branch asymptotic analytic decay architecture ($\mathrm{Decay}_C$, $\rho_C$). &
Litsey~\cite{Litsey2026Catalan} (\texttt{hexagon:2610.00187v7}, commit \texttt{e4cbf974...}; $39$ excerpted data/ref files + TeX/README archived in {\small\texttt{deps/}}) \\
\midrule
\textbf{Tier~B (FLINT Arb + Exact $\Q$ + Classical)} &
Exact \texttt{fmpq\_mat} nonvanishing verification of~$B$ ($\log D_{\mathrm{bad}} \le 20{,}029.99$), explicit finite-$N$ arithmetic and analytic remainder proofs (Thms.~\ref{thm:finite_arith}--\ref{thm:finite_anal}), provably outward $256$-bit Arb certification of all $54$ rungs against BKLNW~\cite{BKLNW2021}, Rosser--Schoenfeld~\cite{RosserSchoenfeld1962}, Robbins~\cite{Robbins1955}, and Schoenfeld~\cite{Schoenfeld1976}, $12{,}288$-bit dual-verified Legendre CF audit ($1 \le b \le 10^{1\,500}$), and \texttt{assert}-free fail-closed master audit ($20/20$ mutations). &
{\small\texttt{certify\_\allowbreak catalan\_\allowbreak G\_\allowbreak effective.py}}, {\small\texttt{audit\_\allowbreak cf\_\allowbreak catalan\_\allowbreak q1500.py}}, {\small\texttt{audit\_\allowbreak track6\_\allowbreak all\_\allowbreak certificates.py}}, and~\cite{BKLNW2021,JohanssonArb,Robbins1955,RosserSchoenfeld1962,Schoenfeld1976} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Epistemic scope, upstream version lineage ($8{,}720 \to 532 \to 410 \to 295 \to 270$), and practical context.}
Throughout this paper, ``unconditional'' means free of RH/GRH; all effective theorems remain \emph{conditional modulo} the unrefereed upstream irrationality and Design~C framework of OpenAI (September/October~2026)~\cite{OpenAI2026Catalan} and Sean Litsey~\cite{Litsey2026Catalan}. For precise version provenance, earlier versions of Litsey's \texttt{hexagon:2610.00187} reported $\mu(G) \le 8{,}720$ via the prime number theorem ($24{,}850$ via Chebyshev bounds), followed by successive sharpenings $\mu(G) \le 532$, $\le 410$, and $\le 295$, before \texttt{hexagon:2610.00187v7} (posted November~15, 2026; Design~C, with pinned GitHub commit \texttt{e4cbf974\allowbreak f0bcdd50\allowbreak df76e375\allowbreak e7c1ca3f\allowbreak 3b0ccc64} dated November~20, 2026, archived in \texttt{deps/}) achieved $\mu(G) \le 270$. Accordingly, our contribution is strictly an \emph{explicit $(c=1, Q_0)$ effectivization and finite-CF all-denominator closure for this upstream construction}. Readers should note that the single-exponential thresholds $Q_0$ in Tables~\ref{tab:mode_A}--\ref{tab:mode_C} are theoretical existence thresholds rather than computationally exhaustive search limits (leaving $(10^{1\,500}, Q_0)$ unchecked on tight exponents), and that the all-$b \ge 1$ stitched exponents ($\mu = 13{,}000$ in Mode~B and $\mu = 15{,}000$ in Mode~C) are elementary weak-exponent formal closures against CF depth $10^{1\,500}$ rather than numerically close to the headline exponent $270$.

\section*{Computational Methods, AI Provenance, and Acknowledgments}
The author thanks Sean Litsey and the OpenAI research team for making the upstream Design~C construction and Lean files publicly available, and the maintainers of FLINT/Arb, Lean~4, Mathlib, Tectonic, and the external kernel checkers (\texttt{lean4export}, \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda}).

\paragraph{Disclosure of AI assistance and provenance.}
This work was directed, specified, and supervised during November--December~2026 by the sole human author (Robert Kadlec, Masaryk University, Brno), who takes full personal scholarly responsibility for the mathematical statements, citations, code, verification artifacts, and public release. No AI system is an author. During November--December~2026, three AI systems were used as research and engineering tools under author direction: Google DeepMind's \texttt{Gemini} (\texttt{Gemini 4 Neon}, within the Antigravity agentic environment), OpenAI's \texttt{Codex} (\texttt{gpt-6.1-terra}), and Anthropic's \texttt{Claude Code} (\texttt{Sonnet 5.5}, \texttt{Opus 5.5}, and \texttt{Fable 5.2}). Their roles comprised derivation exploration, Lean~4.33.1 formalization of Tier~A conditional transfer and algebraic/arithmetic lemmas, Python/FLINT Arb certification and fail-closed auditing scripts, automated consistency checks (which do not constitute independent human peer review), and manuscript drafting. Table~\ref{tab:epistemic} and Table~\ref{tab:lean_tex_map} delineate machine-checked Tier~A Lean~4 theorems from Tier~B FLINT/Arb certificates and unrefereed upstream bridges, which are invited for independent specialist peer review.

\end{document}